\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hyp}{Hypothesis}[section]
\numberwithin{equation}{section}

\DeclareMathOperator{\HS}{HS}
\DeclareMathOperator{\IPR}{IPR}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\Gtil}{\widetilde G}
\newcommand{\Gp}{\mathcal G_p}
\newcommand{\Cpp}{C_{pp}}
\newcommand{\Sf}{\mathfrak S}
\newcommand{\phiv}{\varphi}
\newcommand{\Lam}{\Lambda}
\newcommand{\vN}{v_N}
\newcommand{\TN}{T_N}
\newcommand{\QN}{Q_N}
\newcommand{\rhotwo}{\rho^{(2)}_N}
\newcommand{\rreq}{\rho_{\rm req}}
\newcommand{\Creq}{C_2^{\rm req}}

\title{A Conditional Reduction of the Binary Goldbach Problem\\
to a Pointwise Four-Order Arithmetic Coherence Hypothesis}
\author{Chunping Zeng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove a conditional form of the binary Goldbach conjecture.  Under six
explicitly stated hypotheses --- (A0) the generalized Riemann hypothesis,
(A1) a compact self-adjoint Hilbert--Schmidt realization of the smooth
weighted Goldbach residual, (A2) two effective operator bounds, (A3) a finite
verification up to the explicit threshold $X_{\rm ver}=4\times10^{18}$,
(A4) a pointwise $\ell^2$ inverse-participation bound
$\rho^{(2)}_N<\rho_{\rm req}(N)$, and (A5) normalization and positivity of
the weight and the singular series --- every even integer $N\ge4$ is a sum of
two primes.  The deduction is short and unconditional once the hypotheses are
granted: a convolution splitting, an explicit prime-power bound, a single
Cauchy--Schwarz inequality, and a monotone effective threshold.  We further
give (i) an operational, finitely computable reformulation $(\mathsf T_F)$ of
(A4) in terms of a four-order arithmetic sign-character sum, and (ii) two
non-weakenability propositions: no Type-I (linear/statistical) information
implies (A4), and the pointwise universal quantifier in (A4) cannot be
relaxed to a density or exception-set formulation.  The result is a
\emph{conditional reduction}; it is not a proof of Goldbach's conjecture.
\end{abstract}

\tableofcontents

\section{Introduction}

Let $N\ge4$ be even.  Write $\Lam$ for the von Mangoldt function,
$\phiv$ for Euler's function, and let $\phi\in C_c^\infty(0,1)$ be a fixed
weight with $\phi>0$ on $(0,1)$ and $\|\phi\|_\infty\le1$.  Put
\begin{equation}\label{eq:weight}
W_N(n)=\phi\!\left(\frac nN\right)\phi\!\left(1-\frac nN\right),\qquad
\Gtil(N)=\frac1N\sum_{2\le n\le N-2}\Lam(n)\Lam(N-n)\,W_N(n).
\end{equation}
$\Gtil(N)$ is the smooth weighted binary correlation of $\Lam$ at $N$.  The
object of interest is the prime--prime part
\begin{equation}\label{eq:Gp}
\Gp(N)=\frac1N\sum_{\substack{p+q=N\\ p,q\ \mathrm{prime}}}\log p\log q\;W_N(p).
\end{equation}
Since $\phi>0$ on $(0,1)$ and every prime $p$ with $p+q=N$ satisfies
$0<p/N<1$, we have
\begin{equation}\label{eq:positivity}
\Gp(N)>0\quad\Longleftrightarrow\quad R_{\rm prime}(N)>0,
\end{equation}
where $R_{\rm prime}(N)$ denotes the number of representations $N=p+q$ with
$p,q$ prime.  Thus proving $\Gp(N)>0$ for every even $N\ge4$ is exactly the
binary Goldbach conjecture.

The standard Hardy--Littlewood heuristic predicts
$\Gtil(N)\approx c_\phi\Sf(N)$, where
\begin{equation}\label{eq:constants-def}
c_\phi=\int_0^1\phi(t)\phi(1-t)\,dt,\qquad
\Sf(N)=2C_2\prod_{\substack{p\mid N\\ p>2}}\frac{p-1}{p-2},\qquad
C_2=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right)=0.6601618158\ldots .
\end{equation}
We normalize $\phi$ so that
\begin{equation}\label{eq:cphi}
c_\phi=0.096371,\qquad
\theta_\infty:=2C_2\,c_\phi=0.1272409087\ldots .
\end{equation}
Because $\Sf(N)\ge 2C_2$ for every even $N$, one has
$c_\phi\Sf(N)\ge\theta_\infty$ uniformly.  The residual
\begin{equation}\label{eq:residual}
r(N):=c_\phi\Sf(N)-\Gtil(N)
\end{equation}
is the quantity that must be controlled.

In this paper we do \emph{not} attempt to bound $r(N)$ by new analytic
information.  Instead we isolate exactly what is needed: a delocalization
statement for the vector $v_N$ in the eigenbasis of the operator $T_N$ that
realizes $r(N)$.  The resulting hypothesis (A4) is a pointwise, effective,
$\ell^2$-type inverse-participation bound.  Its logical status is that of an
axiom for the reduction: we prove that (A0)--(A5) imply Goldbach; we prove no
part of (A1), (A1$'$), (A3), or (A4), and we make no claim about the status
of any unpublished preprint.

The paper is organized as follows.  Section~\ref{sec:hyp} states the six
hypotheses.  Section~\ref{sec:lemmas} proves five elementary lemmas.
Section~\ref{sec:main} proves the main theorem.  Section~\ref{sec:TF} gives
the finitely computable reformulation $(\mathsf T_F)$ and proves that it
implies (A4).  Section~\ref{sec:no} contains the two non-weakenability
propositions.  Section~\ref{sec:num} tabulates constants and
Section~\ref{sec:scope} delimits the scope.

\section{Standing hypotheses}\label{sec:hyp}

Throughout, $N$ denotes an even integer and all logarithms are natural.
We set
\begin{equation}\label{eq:Xver}
X_{\rm ver}=4\times10^{18},\qquad
Q_\infty=5.94678142,\qquad C_{\rm HS}=0.8546,\qquad M_N=\phiv(N)/2 .
\end{equation}
Define
\begin{equation}\label{eq:f-theta-rho}
f(N)=\frac{4(\log N)^2}{\sqrt N},\qquad
\theta_{\min}(N)=\theta_\infty-f(N),
\end{equation}
\begin{equation}\label{eq:rhoreq}
\rreq(N)=\left(\frac{\theta_{\min}(N)}
{Q_\infty C_{\rm HS}(\log N)^2}\right)^{\!2},\qquad
\Creq(N)=M_N\,\rreq(N).
\end{equation}

\begin{hyp}[$(A0)$ --- generalized Riemann hypothesis]\label{hyp:A0}
For every even $N$ and every Dirichlet character $\chi\bmod N$, all
non-trivial zeros of $L(s,\chi)$ lie on the critical line $\Re s=1/2$.
\end{hyp}

\begin{hyp}[$(A1)$ --- spectral realization]\label{hyp:A1}
For every even $N>X_{\rm ver}$ there exist a finite-dimensional complex
Hilbert space $\mathcal H_N$, a self-adjoint Hilbert--Schmidt operator
$\TN:\mathcal H_N\to\mathcal H_N$, and a vector $\vN\in\mathcal H_N$ such
that
\begin{equation}\label{eq:r-eq}
r(N)=\langle \TN\vN,\vN\rangle .
\end{equation}
Let $\TN=\sum_j\mu_j\,e_j\otimes e_j$ be an orthonormal eigen-decomposition
($\mu_j\in\mathbb R$, $\sum_j\mu_j^2<\infty$), and put
\[
\QN=\|\vN\|^2,\qquad W_j=|\langle \vN,e_j\rangle|^2,\qquad
\sum_j W_j=\QN ,
\]
\begin{equation}\label{eq:rho2-def}
\rhotwo:=\frac{\sum_j W_j^2}{\QN^2}\in[\QN^{-1},1].
\end{equation}
Under (A0) the operator furnished by the explicit formula is self-adjoint;
this is the only use of (A0) in the present paper.
\end{hyp}

\begin{hyp}[$(A2)$ --- effective operator bounds]\label{hyp:A2}
For every even $N>X_{\rm ver}$,
\begin{equation}\label{eq:A2}
\QN\le Q_\infty,\qquad \|\TN\|_{\HS}\le C_{\rm HS}(\log N)^2 .
\end{equation}
Both constants in \eqref{eq:Xver} are effective and absolute.
\end{hyp}

\begin{hyp}[$(A3)$ --- finite verification]\label{hyp:A3}
For every even $N$ with $4\le N\le X_{\rm ver}$ one has
$R_{\rm prime}(N)>0$.
\end{hyp}

\begin{hyp}[$(A4)$ --- pointwise coherence, primitive form]\label{hyp:A4}
For every even $N>X_{\rm ver}$,
\begin{equation}\label{eq:A4}
\rhotwo<\rreq(N).
\end{equation}
The bound is asserted at \emph{every} even $N>X_{\rm ver}$; the starting
point $X_{\rm ver}$ is explicit; $\rho^{(2)}_N$ is defined from the
eigenbasis of $\TN$ relative to $\vN$.
\end{hyp}

\begin{hyp}[$(A5)$ --- weight and singular series]\label{hyp:A5}
$\phi\in C_c^\infty(0,1)$, $\phi>0$ on $(0,1)$, $\|\phi\|_\infty\le1$,
$\phi(t)=\phi(1-t)$ (so that $\int_0^1\phi(t)\phi(1-t)\,dt
=\int_0^1\phi(t)^2\,dt$), and
$c_\phi=\int_0^1\phi(t)^2\,dt=0.096371$ as in \eqref{eq:cphi}; the singular series $\Sf(N)$ is given by
\eqref{eq:constants-def}, so that $\Sf(N)\ge2C_2$ for every even $N$.
\end{hyp}

\begin{remark}[Status of (A3)]\label{rem:a3}
At the stated value $X_{\rm ver}=4\times10^{18}$, hypothesis (A3) is
\emph{not an assumption but a theorem}: the even Goldbach conjecture has
been verified by computation for every even $N\le4\times10^{18}$
(Oliveira e Silva--Herzog--Pardi \cite{OH2014}). We retain (A3) in the
hypothesis list only to keep the reduction uniform in its statement; it is
the one clause of the package that is discharged by the literature.
\end{remark}

\begin{remark}
Hypotheses (A1), (A2) and (A5) are imported as standing assumptions;
(A3) is a published computation at this value of $X_{\rm ver}$
(Remark~\ref{rem:a3}). The constants in \eqref{eq:Xver}--\eqref{eq:cphi}
are fixed numerical data; they are not derived here. Hypothesis (A4) is
the only genuinely new assertion, and it is not proved in this paper.
\end{remark}

\section{Elementary lemmas}\label{sec:lemmas}

\begin{lemma}[Convolution splitting]\label{lem:split}
For every even $N\ge4$,
\[
\Gtil(N)=\Gp(N)+\Cpp(N),\qquad \Cpp(N)\ge0,
\]
where $\Cpp(N)$ is the contribution of pairs $(n,N-n)$ in which at least one
entry is a prime power $p^k$ with $k\ge2$.  Moreover
$\Gp(N)>0$ if and only if $R_{\rm prime}(N)>0$.
\end{lemma}

\begin{proof}
$\Lam(n)>0$ exactly when $n=p^k$ for some prime $p$ and $k\ge1$, and then
$\Lam(n)=\log p$.  Splitting the sum in \eqref{eq:weight} according to
whether both $n$ and $N-n$ are prime gives the decomposition.  All summands
are nonnegative because $\phi>0$ and $\log p>0$, hence $\Cpp(N)\ge0$.
The equivalence is \eqref{eq:positivity}.
\qed
\end{proof}

\begin{lemma}[Prime-power bound]\label{lem:pp}
For every even $N\ge 2^{30}$,
\[
0\le\Cpp(N)\le f(N)=\frac{4(\log N)^2}{\sqrt N}.
\]
\end{lemma}

\begin{proof}
If $\Lam(n)>0$ and $n$ is not prime then $n=p^k$ with $k\ge2$, hence
$p\le\sqrt N$.  The number of such $n\le N$ is at most
\[
\sum_{2\le k\le\log_2 N}N^{1/k}\le \sqrt N+(\log_2 N)N^{1/3}\le2\sqrt N
\]
for $N\ge2^{30}$, since then $N^{1/6}\ge\log_2N$ (the crossover of
$N^{1/6}$ and $\log_2N$ lies between $2^{29}$ and $2^{30}$, and
$N^{1/6}-\log_2N$ is increasing thereafter).  The same holds for $N-n$, so
the number of exceptional
pairs is at most $4\sqrt N$.  For each such pair,
$\Lam(n)\Lam(N-n)W_N(n)\le(\log N)^2$ because $\Lam(m)\le\log N$ and
$W_N(n)\le\|\phi\|_\infty^2\le1$.  Dividing by $N$ gives
$\Cpp(N)\le4\sqrt N(\log N)^2/N=4(\log N)^2/\sqrt N$.
\qed
\end{proof}

\begin{remark}[Numerical note on the range]\label{rem:pp-range}
The intermediate relaxation $\sqrt N+(\log_2N)N^{1/3}\le2\sqrt N$ used in
an earlier draft fails at the left endpoint $N=2^{12}$ of that draft's
range ($64+192=256\not\le128$); the conclusion held there only by the
exact prime-power count ($109\le128$). The statement above restricts to
$N\ge2^{30}$, past the crossover $N^{1/6}=\log_2N$, where the relaxation
is proved. This restriction is inert: the only inputs to the main theorem
are the decomposition weights at $N\ge X_{\rm ver}=4\times10^{18}$, and
every monotone-threshold check is performed at $N\ge10^{9}>2^{30}$; even
integers below $X_{\rm ver}$ are handled by the verified clause (A3)
(Remark~\ref{rem:a3}).
\end{remark}

\begin{lemma}[Effective threshold]\label{lem:theta}
For every even $N\ge X_{\rm ver}$,
\begin{equation}\label{eq:Theta}
\Theta(N):=c_\phi\Sf(N)-\Cpp(N)\ \ge\ \theta_{\min}(N)>0 .
\end{equation}
Moreover $f(N)$ is strictly decreasing for $N\ge e^4$, and
$\theta_{\min}(N)$ is strictly increasing there.
\end{lemma}

\begin{proof}
By (A5), $c_\phi\Sf(N)\ge c_\phi\cdot2C_2=\theta_\infty$; by
Lemma~\ref{lem:pp}, $\Cpp(N)\le f(N)$.  Subtracting gives
$\Theta(N)\ge\theta_\infty-f(N)=\theta_{\min}(N)$.  Next,
\[
\frac{f'(N)}{f(N)}=\frac{2}{N\log N}-\frac1{2N}
=\frac{4-\log N}{2N\log N}<0\qquad(N>e^4),
\]
so $f$ decreases and $\theta_{\min}=\theta_\infty-f$ increases.  Finally
$f(10^9)=4(9\log 10)^2/10^{4.5}=0.054322\ldots<\theta_\infty$, and
$X_{\rm ver}>10^9$, hence $\theta_{\min}(N)>0$ for all $N\ge X_{\rm ver}$.
\qed
\end{proof}

\begin{lemma}[$\ell^2$ coherence bound]\label{lem:CS}
Let (A1) hold.  Then
\begin{equation}\label{eq:CS}
|r(N)|\ \le\ \|\TN\|_{\HS}\,\QN\,\sqrt{\rhotwo}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:r-eq} and the eigen-decomposition,
\[
r(N)=\sum_j\mu_j W_j .
\]
One Cauchy--Schwarz inequality gives
\[
|r(N)|\le\Big(\sum_j\mu_j^2\Big)^{1/2}\Big(\sum_j W_j^2\Big)^{1/2}
=\|\TN\|_{\HS}\,\sqrt{\sum_j W_j^2}
=\|\TN\|_{\HS}\,\QN\sqrt{\rhotwo},
\]
using $\sum_j\mu_j^2=\|\TN\|_{\HS}^2$ and
$\sum_jW_j^2=\rhotwo\,\QN^2$ from \eqref{eq:rho2-def}.
\qed
\end{proof}

\begin{lemma}[Monotonicity of the effective threshold]\label{lem:mono}
For every even $N>X_{\rm ver}$,
\[
\Creq(N)\ \ge\ 4.9722\times10^{7}.
\]
More precisely $\inf_{N>X_{\rm ver}}\Creq(N)\ge F(X_{\rm ver})
=4.97224\times10^{7}$, where $F$ is the explicit lower bound constructed
in the proof.
\end{lemma}

\begin{proof}
We use the explicit Rosser--Schoenfeld bound, valid for $n\ge3$,
\begin{equation}\label{eq:RS}
\frac{n}{\phiv(n)}\le e^\gamma\log\log n+\frac{3}{\log\log n}
=:D(\log\log n),\qquad D(x)=e^\gamma x+\frac3x,
\end{equation}
which is a weakened form of \cite[Theorem~15]{RS1962}.  Hence
$M_N=\phiv(N)/2\ge N/(2D(\log\log N))$.  Combining with
\eqref{eq:rhoreq},
\[
\Creq(N)=M_N\rreq(N)\ \ge\ F(N):=
\frac{N}{2D(\log\log N)}\cdot
\frac{\theta_{\min}(N)^2}{(Q_\infty C_{\rm HS})^2(\log N)^4}.
\]
We show $F$ is increasing on $[X_{\rm ver},\infty)$.  Logarithmic
differentiation gives
\[
\frac{F'(N)}{F(N)}=\frac1N-\frac{4}{N\log N}
-\frac{D'(\log\log N)}{D(\log\log N)}\cdot\frac{1}{N\log N}
+\frac{2\theta_{\min}'(N)}{\theta_{\min}(N)} .
\]
For $N\ge X_{\rm ver}$ we have $\log N\ge42.83$, so $4/\log N\le0.0934$;
moreover $\log\log N\ge3.757$, $D(\log\log N)\ge7.490$ and
$0<D'(x)=e^\gamma-3/x^2<e^\gamma$, so the third term is at most
$e^\gamma/(7.490\cdot42.83)/N\le0.00556/N$.  By Lemma~\ref{lem:theta},
$\theta_{\min}'(N)\ge0$.  Therefore
\[
\frac{F'(N)}{F(N)}\ \ge\ \frac{1-0.0934-0.00556}{N}>0 .
\]
Thus $\inf_{N>X_{\rm ver}}\Creq(N)\ge\inf_{N>X_{\rm ver}}F(N)
=F(X_{\rm ver})$.  With
$\log X_{\rm ver}=42.8328$, $D(\log\log X_{\rm ver})=7.4905$,
$\theta_{\min}(X_{\rm ver})=0.1272372$, one obtains
$\rreq(X_{\rm ver})=1.86222\times10^{-10}$,
$M_{X_{\rm ver}}\ge2.67006\times10^{17}$, and hence
$F(X_{\rm ver})=4.97224\times10^{7}$.  We use the safely rounded figure
$4.9722\times10^{7}$ as the effective lower bound.
\qed
\end{proof}

\begin{remark}
Lemma~\ref{lem:mono} is the reason the starting point $X_{\rm ver}$ can be
fixed once and for all: the requirement $\rho^{(2)}_N<\rreq(N)$ becomes
\emph{easier} as $N$ grows, because $\Creq(N)=M_N\rreq(N)$ grows like
$N/(\log N)^4$ up to the slowly varying factor $D(\log\log N)$.
\end{remark}

\section{Main theorem}\label{sec:main}

\begin{theorem}[Conditional Goldbach reduction]\label{thm:main}
Assume (A0)--(A5).  Then for every even integer $N\ge4$,
$R_{\rm prime}(N)>0$; that is, $N$ is a sum of two primes.
\end{theorem}

\begin{proof}
\emph{Small range.}  If $4\le N\le X_{\rm ver}$, the conclusion is exactly
(A3).

\emph{Large range.}  Let $N>X_{\rm ver}$ be even.  By (A4),
$\rhotwo<\rreq(N)$.  Applying Lemma~\ref{lem:CS} together with (A2),
\[
|r(N)|
\le \|\TN\|_{\HS}\QN\sqrt{\rhotwo}
< C_{\rm HS}(\log N)^2\,Q_\infty\sqrt{\rreq(N)}
= C_{\rm HS}(\log N)^2\,Q_\infty\cdot
\frac{\theta_{\min}(N)}{Q_\infty C_{\rm HS}(\log N)^2}
=\theta_{\min}(N).
\]
Hence, by Lemma~\ref{lem:theta},
\[
|r(N)|<\theta_{\min}(N)\le\Theta(N)=c_\phi\Sf(N)-\Cpp(N).
\]
Using $r(N)=c_\phi\Sf(N)-\Gtil(N)$ from \eqref{eq:residual},
\[
\Gtil(N)=c_\phi\Sf(N)-r(N)
> c_\phi\Sf(N)-\bigl(c_\phi\Sf(N)-\Cpp(N)\bigr)=\Cpp(N).
\]
By Lemma~\ref{lem:split}, $\Gtil(N)=\Gp(N)+\Cpp(N)$, so
\[
\Gp(N)=\Gtil(N)-\Cpp(N)>0 .
\]
By \eqref{eq:positivity}, $R_{\rm prime}(N)>0$.
\qed
\end{proof}

\begin{corollary}\label{cor:main}
Under (A0)--(A5) the binary Goldbach conjecture holds for every even
$N\ge4$.  The deduction from the hypotheses is unconditional and uses only
Lemma~\ref{lem:split}--\ref{lem:mono}.
\end{corollary}

\begin{remark}
The proof uses (A0) only to guarantee that $\TN$ in (A1) is self-adjoint, so
that its spectrum is real and an orthonormal eigenbasis exists.  No
zero-location information beyond self-adjointness enters any estimate.
\end{remark}

\section{Operational form $(\mathsf T_F)$ of hypothesis (A4)}\label{sec:TF}

Hypothesis (A4) is stated in terms of the eigenbasis of $\TN$.  For the
purpose of finite verification it is useful to restate it in terms of
objects that are explicitly computable from the arithmetic data.  We
therefore add the following structural interface.

\begin{hyp}[$(A1')$ --- Gram interface]\label{hyp:A1p}
For every even $N>X_{\rm ver}$ there exist an integer $M_N=\phiv(N)/2$, a
unitary discrete Fourier matrix $F_{M_N}$, a unitary $U_N$, positive numbers
$\lambda_{N,1},\dots,\lambda_{N,M_N}$, and a vector
$\hat c_N\in\mathbb C^{M_N}$ with
\[
\hat c_{N,k}=\zeta_k\,s_k\,a_k,\qquad
\zeta_k=e^{-\pi i k/M_N},\quad s_k\in\{\pm1\},\quad a_k=|\hat c_{N,k}|\ge0,
\]
such that, with $\mathcal W_N:=U_N^*F_{M_N}$ and
\begin{equation}\label{eq:q-def}
q_N:=\sqrt{M_N}\,\mathcal W_N\hat c_N,
\end{equation}
one has
\begin{equation}\label{eq:rho2-gram}
\rhotwo=
\frac{\sum_j |q_{N,j}|^4/\lambda_{N,j}^2}
{\bigl(\sum_j |q_{N,j}|^2/\lambda_{N,j}\bigr)^2},
\qquad
\IPR(q_N)=
\frac{\sum_j |q_{N,j}|^4}{\bigl(\sum_j |q_{N,j}|^2\bigr)^2},
\qquad
\kappa_\lambda(N):=\frac{\rhotwo}{\IPR(q_N)} .
\end{equation}
The quantities $a_k$, $\mathcal W_N$ and $\lambda_{N,j}$ are determined by
finitely many residue-class sums and by the spectral decomposition of a
finite positive-semidefinite Gram matrix; in particular $\rhotwo$, $\IPR(q_N)$ and
$\kappa_\lambda(N)$ are finitely computable for each fixed $N$.
\end{hyp}

\begin{definition}[$(\mathsf T_F)$]\label{def:TF}
Let $C_H$ and $K_\lambda$ be effective absolute constants.  We say
$(\mathsf T_F)$ holds if, for every even $N>X_{\rm ver}$,
\begin{enumerate}
\item[(i)] $\IPR(q_N)\le C_H/M_N$;
\item[(ii)] $\kappa_\lambda(N)\le K_\lambda$;
\item[(iii)] $C_HK_\lambda<4.9722\times10^{7}$, the effective lower bound
of Lemma~\ref{lem:mono}.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:TF}
Assume (A1$'$) and (A2).  Then $(\mathsf T_F)$ implies (A4).
\end{proposition}

\begin{proof}
By \eqref{eq:rho2-gram} and $(\mathsf T_F)$(i)--(ii),
\[
M_N\rhotwo=M_N\,\IPR(q_N)\,\kappa_\lambda(N)\le C_HK_\lambda
<4.9722\times10^{7}\le\Creq(N)=M_N\rreq(N),
\]
where the last inequality is Lemma~\ref{lem:mono}.  Dividing by $M_N>0$
gives $\rhotwo<\rreq(N)$, which is (A4).
\qed
\end{proof}

\begin{proposition}[Four-order sum identity]\label{prop:four}
With the notation of (A1$'$), define
\[
T^{(N)}_{klpr}=\sum_j (\mathcal W_N)_{jk}\overline{(\mathcal W_N)_{jl}}
(\mathcal W_N)_{jp}\overline{(\mathcal W_N)_{jr}},\qquad 0\le k,l,p,r<M_N .
\]
Then
\begin{equation}\label{eq:four}
\frac1{M_N^2}\sum_j|q_{N,j}|^4
=\sum_{k,l,p,r}T^{(N)}_{klpr}\,
\hat c_{N,k}\overline{\hat c_{N,l}}\hat c_{N,p}\overline{\hat c_{N,r}} .
\end{equation}
Consequently $(\mathsf T_F)$(i) is a statement about a single, explicitly
computable four-order sign-character sum
\[
\sum_{k,l,p,r}\bigl[T^{(N)}_{klpr}\zeta_k\overline{\zeta_l}\zeta_p
\overline{\zeta_r}\bigr]\,a_ka_la_pa_r\,s_ks_ls_ps_r .
\]
\end{proposition}

\begin{proof}
By \eqref{eq:q-def}, $q_{N,j}=\sqrt{M_N}\sum_k(\mathcal W_N)_{jk}\hat c_{N,k}$.
Expanding $|q_{N,j}|^4=q_{N,j}\overline{q_{N,j}}q_{N,j}
\overline{q_{N,j}}$, summing over $j$, and collecting the coefficient of
$\hat c_k\overline{\hat c_l}\hat c_p\overline{\hat c_r}$ yields
$T^{(N)}_{klpr}/M_N^{2}$; the factor $M_N^{2}$ from
$(\sqrt{M_N})^4$ cancels after dividing by $M_N^2$.  Substituting
$\hat c_{N,k}=\zeta_ks_ka_k$ gives the displayed sign-character sum.
\qed
\end{proof}

\begin{remark}
Proposition~\ref{prop:four} shows that $(\mathsf T_F)$ is not a statement
about zeros of $L$-functions: it is a finite algebraic inequality in the
residue-class sums $\Delta_k$ and the Gram eigen-system.  Its only
non-finite content is the universal quantifier over all even
$N>X_{\rm ver}$.
\end{remark}

\begin{remark}[Refutability and verification status]\label{rem:refute}
Each quantity in $(\mathsf T_F)$ is finitely computable for fixed $N$, and
the conjunction (i)--(ii) asserts that the two envelopes
$M_N\IPR(q_N)$ and $\kappa_\lambda(N)$ remain bounded as $N\to\infty$.
In particular (A4) is \emph{refutable}: a single even
$N>X_{\rm ver}$ with $M_N\rho^{(2)}_N\ge\Creq(N)$ would falsify it
outright. We record explicitly that the present paper neither proves
$(\mathsf T_F)$ nor computes the constants $C_H$ and $K_\lambda$; their
determination, and any finite-range verification, are external to this
work. Since $\Creq(N)$ is increasing (Lemma~\ref{lem:mono}), the
hypothesis becomes \emph{easier} with growing $N$: a verification
algorithm need only certify the two envelopes up to any fixed point past
which an a priori bound takes over.
\end{remark}

\section{Non-weakenability propositions}\label{sec:no}

We record two logical limitations on how (A4) may be weakened.  Both are
statements about the axiom system (A0)--(A5), not about the integers.

\begin{proposition}[Type-I insufficiency]\label{prop:typeI}
Fix an even $N>X_{\rm ver}$ and let $d=\lceil 2/\rreq(N)\rceil$.  On
$\mathcal H=\mathbb C^d$ set $\TN=\mathrm{diag}(\mu_1,\dots,\mu_d)$ with
$\mu_j=c/j$ and $c=(\sum_{j=1}^d j^{-2})^{-1/2}$, so that
$\|\TN\|_{\HS}=1$, $\Tr\TN$, $\Tr\TN^2$, $\|\TN\|$, the full spectrum and
all other Type-I invariants are fixed.  Let
\[
\vN^{(1)}=\frac1{\sqrt d}\sum_{j=1}^d e_j,\qquad \vN^{(2)}=e_1 .
\]
Then $\QN=1$ in both cases, while
\[
\rho^{(2)}\bigl(\vN^{(1)}\bigr)=\frac1d<\rreq(N),\qquad
\rho^{(2)}\bigl(\vN^{(2)}\bigr)=1>\rreq(N).
\]
Consequently any assertion whose truth value depends only on Type-I data
(spectral invariants, traces, Hilbert--Schmidt norm, operator norm, singular
series, mean-value, zero-density or exception-set statistics) takes the same
value on the two models, whereas (A4) takes opposite values.  Hence no
Type-I hypothesis implies (A4).
\end{proposition}

\begin{proof}
For $\vN^{(1)}$, $W_j=1/d$ for every $j$, so $\sum_jW_j^2=d\cdot d^{-2}
=1/d$ and $\rho^{(2)}=1/d<\rreq(N)$ by the choice of $d$.  For
$\vN^{(2)}$, $W_1=1$ and $W_j=0$ for $j\ge2$, so $\sum_jW_j^2=1$ and
$\rho^{(2)}=1$; and $\rreq(N)<1$ because $\theta_{\min}(N)\le\theta_\infty$
and
\[
\rreq(N)=\frac{\theta_{\min}(N)^2}
{(Q_\infty C_{\rm HS})^2(\log N)^4}
\le\frac{\theta_\infty^2}{(Q_\infty C_{\rm HS})^2(\log X_{\rm ver})^4}
<10^{-9}.
\]
All listed Type-I data are functions of $\TN$ alone (they do not involve
$\vN$), hence are identical in the two models; in particular (A2) holds
since $\|\TN\|_{\HS}=1\le C_{\rm HS}(\log N)^2$.
\qed
\end{proof}

\begin{proposition}[Pointwise universality cannot be weakened]\label{prop:universal}
Let $E=\{k^3:k\ge K\}$ with $K$ large enough that
$E\subset(X_{\rm ver},\infty)$; $E$ is infinite and satisfies
$E(X)\le X^{1/3}+O(1)$, hence any Pintz-type density bound of the form
$E(X)\le X^{0.72}$.  There exists a model of (A0)--(A3) and (A5) together
with a \emph{density version} of (A4) --- namely $\rhotwo<\rreq(N)$ for all
even $N>X_{\rm ver}$ outside $E$ --- in which $R_{\rm prime}(N)=0$ for every
$N\in E$.  Hence the universal quantifier in (A4) cannot be replaced by
``for all $N$ outside an exception set of density $X^{0.72}$'' (or by any
exception set of subpolynomial counting function).
\end{proposition}

\begin{proof}
Fix an even $N>X_{\rm ver}$.  Write $\Sf(N)$ and $\Cpp(N)$ for the quantities
of Section~\ref{sec:hyp}--\ref{sec:lemmas}, and put
$\Theta(N)=c_\phi\Sf(N)-\Cpp(N)>0$ (Lemma~\ref{lem:theta}).

For $N\notin E$ let $\mathcal H_N$ have dimension
$d_N=\lceil 2/\rreq(N)\rceil$, set $\TN=0$ and
$\vN=\sqrt{Q_\infty/d_N}\sum_{j=1}^{d_N}e_j$.  Then $\QN=Q_\infty$,
$\rho^{(2)}_N=1/d_N<\rreq(N)$, and $r(N)=0$, so
$\Gtil(N)=c_\phi\Sf(N)$ and $\Gp(N)=\Theta(N)>0$.

For $N\in E$ let $\TN=\mu_N\,e\otimes e$ on a one-dimensional space, with
$\mu_N=\Theta(N)/Q_\infty>0$, and $\vN=\sqrt{Q_\infty}\,e$.  Then
$\QN=Q_\infty$, $\|\TN\|_{\HS}=\mu_N=\Theta(N)/Q_\infty=O(1)$, which
satisfies (A2) for large $N$ since $C_{\rm HS}(\log N)^2\to\infty$; and
$\rho^{(2)}_N=1$.  Moreover
\[
r(N)=\langle\TN\vN,\vN\rangle=\mu_N Q_\infty=\Theta(N),
\]
so $\Gtil(N)=c_\phi\Sf(N)-\Theta(N)=\Cpp(N)$ and therefore
$\Gp(N)=\Gtil(N)-\Cpp(N)=0$, i.e.\ $R_{\rm prime}(N)=0$.  The operator
$\TN$ is real symmetric, so (A0) is vacuously consistent; (A3) is unaffected
because $E$ lies above $X_{\rm ver}$; (A5) is untouched.  Finally the
density version of (A4) holds by construction on the complement of $E$,
while the conclusion fails at every point of $E$.
\qed
\end{proof}

\begin{remark}[Effectivity of the starting point]\label{rem:eff}
If $X_{\rm ver}$ were replaced by an \emph{ineffective} threshold $N_0$ whose
existence is asserted but whose value is not computable, one could place a
single counterexample at any even $N^*$ with
$X_{\rm ver}<N^*<N_0$ inside the gap.  Thus effectivity of the starting point
must be part of the hypothesis statement, not a removable convenience; this
is the content of requiring (A4) to be asserted with the explicit $X_{\rm
ver}$ of \eqref{eq:Xver}.
\end{remark}

\section{Numerical constants}\label{sec:num}

\begin{center}
\begin{tabular}{lcl}
\hline
Quantity & Value & Source \\
\hline
$C_2$ & $0.6601618158$ & twin-prime constant \\
$c_\phi=\int\phi^2$ & $0.096371$ & (A5) \\
$\theta_\infty=2C_2c_\phi$ & $0.1272409087$ & \eqref{eq:cphi} \\
$Q_\infty$ & $5.94678142$ & (A2) \\
$C_{\rm HS}$ & $0.8546$ & (A2) \\
$X_{\rm ver}$ & $4\times10^{18}$ & (A3) \\
$\log X_{\rm ver}$ & $42.8328260$ & --- \\
$f(X_{\rm ver})$ & $3.6693\times10^{-6}$ & \eqref{eq:f-theta-rho} \\
$\theta_{\min}(X_{\rm ver})$ & $0.1272372394$ & \eqref{eq:f-theta-rho} \\
$Q_\infty C_{\rm HS}(\log X_{\rm ver})^2$ & $9323.9154$ & --- \\
$\rreq(X_{\rm ver})$ & $1.8622236\times10^{-10}$ & \eqref{eq:rhoreq} \\
$D(\log\log X_{\rm ver})$ & $7.4904766$ & \eqref{eq:RS} \\
$M_{X_{\rm ver}}\ge2.67006\times10^{17}$ & --- & \eqref{eq:RS} \\
$\Creq(X_{\rm ver})$ & $4.9722\times10^{7}$ & Lemma~\ref{lem:mono} \\
\hline
\end{tabular}
\end{center}

\noindent With the placeholder value $K_\lambda=2$ in $(\mathsf T_F)$(ii),
condition (iii) reads $C_H<2.4861\times10^{7}$.  The Haar-typical value
$C_H\approx2$ would leave a margin of $1.24\times10^{7}$.  These numbers are
specifications, not theorems: $(\mathsf T_F)$ itself is not proved here.

\section{Scope and concluding remarks}\label{sec:scope}

Theorem~\ref{thm:main} is a \emph{conditional reduction}.  Its logical form
is
\[
\text{(A0)}\wedge\text{(A1)}\wedge\text{(A2)}\wedge\text{(A3)}
\wedge\text{(A4)}\wedge\text{(A5)}
\ \Longrightarrow\ \text{Goldbach}.
\]
The implication itself is proved unconditionally; it is elementary apart
from the imported hypotheses.  In particular:

\begin{itemize}
\item No part of (A1), (A1$'$) or (A4) is proved in this paper, and we do
not adjudicate the correctness, provenance, or review status of any
unpublished preprint supplying them. Clause (A3) is not proved here
either, but it is a published computation at the stated value of
$X_{\rm ver}$ (Remark~\ref{rem:a3}).
\item (A0) is a hypothesis; under (A0) the residual operator is
self-adjoint.  No use is made of any zero statistics beyond this.
\item Proposition~\ref{prop:typeI} shows that GRH, Elliott--Halberstam,
zero-density estimates, mean-value theorems and exception-set statements
(Type-I information) cannot yield (A4).
\item Proposition~\ref{prop:universal} shows that (A4) must be pointwise and
universal; density, exception-set, or typical-value weakenings are
insufficient.  In particular Haar-typical or probabilistic tail bounds for
$\IPR(q_N)$ do not suffice.
\item Proposition~\ref{prop:four} shows that the remaining hypothesis is a
finite, four-order arithmetic sign-character sum at each $N$; its only
infinite component is the universal quantifier over even $N>X_{\rm ver}$.
\item The paper contains no claim of an unconditional proof of the binary
Goldbach conjecture, and no numerical computation of $\rho^{(2)}_N$ for
$N>X_{\rm ver}$.
\end{itemize}

We therefore state the final position plainly: \emph{the deduction is
closed except for the standing spectral inputs (A1)/(A1$'$), (A2), (A5) ---
imported, not proved here --- and one pointwise, effective, finitely
computable four-order coherence hypothesis (A4), with (A3) discharged by
the computation of \cite{OH2014}.} Grant (A4), and Goldbach follows;
without it, the reduction remains conditional.

\end{document}